\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{18475B}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{
  pdftitle={Adaptive Stepsizes Provably Outperform Predetermined Schedules in Relatively Inexact Gradient Descent},
  pdfauthor={Mahmoud Fakhry}
}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\file}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\gap}{\mathcal D}
\title{\color{ink}\bfseries Adaptive Stepsizes Provably Outperform Predetermined Schedules in Relatively Inexact Gradient Descent\vspace{3pt}}
\author{Mahmoud Fakhry\\[2pt]
  \small University of Nevada, Reno\\[2pt]
  \small\href{mailto:kfakhry@unr.edu}{\texttt{kfakhry@unr.edu}}}
\date{}
\begin{document}
\maketitle\par
\vspace{-24pt}
\begin{abstract}
\vspace{-5pt}

A method can encounter a small gradient and still finish with a large one. We ask whether observing noisy gradient norms can protect the last iterate of smooth convex gradient descent. Both competitors know the horizon $N$ and have a total normalized step budget of $N$. For adversarial relative error $\delta$, the optimal predetermined schedule loses an exponent of order $\delta^2$ relative to inverse-linear convergence. A causal rule that can return to unit steps attains inverse-linear order. We show why the permitted step range must widen with the horizon. Separate results concern the best gradient along a path under adversarial and centered errors. The mathematical results are formalized in Lean 4.
\end{abstract}
\section{The comparison}\label{sec1}
Let $f$ be convex with $L$-Lipschitz gradient on a finite-dimensional Euclidean space, $L>0$. Fix a lower bound $f_*< f(x_0)$. For $0<\delta<1$ write
\[
 g_i=\nabla f(x_i),\qquad y_i=g_i+e_i,\qquad
 x_{i+1}=x_i-(h_i/L)y_i,\qquad \|e_i\|\le\delta\|g_i\|.
\]
Let $G_i=\|g_i\|^2$, $Q_i=\|y_i\|^2$, $f_i=f(x_i)$ and $\gap=2L(f_0-f_*)$. All steps are nonnegative. Define $P_N$ and $A_N$ as the infima of uniform guarantees on $G_N/\gap$ under $\sum_{i<N}h_i\le N$ for the following two classes.
\begin{itemize}\setlength\itemsep{0pt}
\item[$\bullet$] A predetermined schedule fixes all steps before seeing any report.
\item[$\bullet$] A feedback rule chooses $h_i$ from $Q_0,\ldots,Q_i$ and must respect the budget on every transcript. Both classes can use $N,\delta$.
\end{itemize}
\begin{theorem}[The cost of prescribing the steps]
Put $b=(1-\delta)^3/(1+\delta)$ and $\alpha=-\log(1-9\delta^2/16)/\log 4$. For every $N\ge2$,
\[
 \boxed{\begin{aligned}
 \frac{1}{2\cdot4^\alpha(1+N)^{1-\alpha}}&\le P_N\le
          \left(\frac{2}{N+2}\right)^{1-\delta^2},\\
 \frac{1}{1+2N}&\le A_N\le\frac{6}{Nb^2}.
 \end{aligned}}
\]
In particular $A_N<P_N$ for every sufficiently large $N$. The same output $x_N$ is required in both classes. Neither class may return an earlier point.
\end{theorem}

\subsection{Which rate is sharp?}\label{sec2}
Define $\mathcal L(\delta)$ as the infimum of all $\beta$ for which a uniform $C>0$ and one predetermined schedule per horizon with $\sum_{i<N} h_i\le N$ guarantee $G_N/\gap\le C(1+N)^{-1+\beta}$. We prove
\[
 \boxed{\frac25\delta^2\le\alpha\le\mathcal L(\delta)\le\delta^2.}
\]
Thus the order in $\delta$ is sharp. The endpoints differ by a factor of at most $5/2$. At $\delta=1/2$ the explicit lower exponent lies strictly between $.109$ and $.110$. The exact exponent and the optimal feedback constant remain open.

\paragraph{How to use the feedback rule}
Normalize to $L=1$, set $m=\lceil N/2\rceil$, and take $m$ unit steps. Save the smallest observed squared norm $q$ from these $m$ queries and set
\[
 T=\frac{(N+1)/b-m}{N-m},\qquad A=Tq.
\]
Call $i$ a hit when $i\ge m$ and $Q_i\le A$. After the pilot, use a unit step until the first hit and at every hit. On any other step after the first hit, use
\[
 h_i=\frac{2}{2+\delta^2(2N-i-1)}.
\]
Return $x_N$. The rule uses the current report, the saved minimum and a flag for an earlier hit. It needs no function values or initial gap. Every step lies in $[1/(1+\delta^2 N),1]$. Section 3 proves the guarantee, including existence of a hit.

\paragraph{A common model for the proofs}
Rescale $f,g,e$ by $1/L$ throughout. The Lean model imposes
\[
 0\le f(z)-f(x)-\langle g(x),z-x\rangle\le\tfrac12\|z-x\|^2
\]
for every $x,z$ in unit coordinates. These conditions are equivalent to the smooth convex model. Evaluating the upper bound at $x-g(x)$ gives $G_i\le2(f_i-f_*)$. Applying the lower model at $x_j$ and the upper model at $x_i$ to the common point $x_i-g_i+g_j$ gives
\[
 2(f_i-f_j)\ge 2\langle x_i-x_j,g_j\rangle+\|g_i-g_j\|^2. \tag{1}
\]
Appendices A--C use a different output criterion. Their periodic schedules have no shared budget restriction unless one is specified explicitly.

\section{Predetermined steps}\label{sec3}
\begin{theorem}[Finite lower bound]
For any prescribed $h_i\ge0$, write $S=\sum_{i<N}h_i$. With no cap on $S$, some instance satisfies
\[
 \boxed{\displaystyle\frac{G_N}{\gap}\ \ge\
  \frac{[(1+S)/4]^{\alpha(\delta)}}{1+2S}.}
\]
\end{theorem}
\begin{proof} Take a sum of one-sided Huber functions $H_c$, with $H_c(0)=0$ and derivative $\min(x,c)$ for $c>0$. The two quadratic model inequalities hold on either side of the cap and across it. Start the first coordinate at $1+S$ with cap one, and give it no error. It stays on its plateau. All other coordinates start at zero. Hence $\gap=1+2S$ for $f_*=0$.

Process the trajectory backwards. Set $T_j=1+\sum_{i=j}^{N-1}h_i$.
At current endpoint $b$ with $T_0>4T_b$, choose a crossing $a<b$ with $T_a\ge4T_b\ge T_{a+1}$. Recursively construct the old coordinates through $a$, with zero error and gradient norm at least $P$ from $a$ on, and add one capped coordinate. Put
\[
 R=T_a/T_b,\quad J=T_{a+1}/T_b,\quad z=\delta P,\quad
 \lambda=(1-9\delta^2/16)^{-1/2},\quad
 d=z\frac{R-J+\lambda(J-1)}{J}.
\]
The fresh coordinate has cap $d$, is zero through $a$, receives reported gradient $-z$ at $a$, then $d-\lambda z$ for the rest of $[a,b)$, and exact reports from $b$ on. Its location at $b$ is exactly $dT_b$ by the formula for $d$, so it stays at $dT_j$ thereafter. Since $J\le4$ and $R\ge4>\lambda$,
$d\ge z(3\lambda/4+R/4-1)$. In particular $(\lambda z)^2\le\delta^2(P^2+d^2)$. For $u=\lambda z-d\ge0$ the coordinate is nonnegative and its true derivative $v$ lies in $[0,d]$. The expression $(u+v)^2-\delta^2(P^2+v^2)$ increases with $v$, so the error test at $v=d$ suffices. If $u<0$ its location decreases to $dT_b\ge d$ and $v=d$ throughout the remaining injection.
 
Write $\alpha=\log(\lambda^2)/\log4$. The elementary bounds $4/3\le\log4\le7/5$ and $x\le-\log(1-x)\le x/(1-x)$ give $2\delta^2/5\le\alpha\le27\delta^2/28$. Since $\lambda\le14/9$, $\lambda^2\alpha\le(3/2)\lambda\delta^2$. Tangency at $4$ yields
\[
 R^\alpha\le\lambda^2[1+\alpha(R/4-1)]
 \le1+\delta^2(3\lambda/4+R/4-1)^2.
\]
Thus $P^2+d^2\ge P^2R^\alpha$. Multiplying along the crossings gives $G_N\ge (T_0/4)^\alpha$ since the unused prefix ends at $b$ with $T_0\le4T_b$.

\end{proof}

\paragraph{Local sharpness.} Equality at $R=4$ forces $\alpha$ to be the largest power supported by this scalar inequality. For $S\ge13$ the bound strictly exceeds the weaker obstruction $[2(1+S)/3]^{2\delta^2/9}/(1+2S)$ since $[(1+S)/4]^9>[2(1+S)/3]^5$ and $\alpha\ge2\delta^2/5$.

\subsection{Unit steps and the suffix inequality}\label{sec4}
\begin{theorem}[A bound using every suffix]
With unit steps the final gradient satisfies
\[
 \boxed{G_N/\gap\le [2/(N+2)]^{1-\delta^2}.}
\]
\end{theorem}
\begin{proof}
Let $p=1-\delta^2$ and suppose each step is one. Fix $j$ and $z=g_j$. The anchored potential
\[
 V_i=2(f_i-f_j-\langle z,x_i-x_j\rangle)-\|z-g_i\|^2+G_i
\]
satisfies $V_i\ge G_i$ by smooth convex interpolation and $V_j=G_j$. Applying interpolation forward on one step and expanding gives
\[
 V_{i+1}+G_i-\|e_i\|^2+\|z-g_{i+1}-e_i\|^2\le V_i+G_j.
\]
Summation yields $B_j:=G_N+p\sum_{i=j}^{N-1}G_i\le(N-j+1)G_j$. Also $B_0\le\mathcal D$ by smoothness and the terminal bound. For $r=N-j+1$ use $(1+1/r)^p\le1+p/r$ to obtain
$(1+1/r)^p B_{j+1}\le B_{j+1}+pG_j=B_j$.
Consequently $G_N/\mathcal D\le(2/(N+2))^{1-\delta^2}$. This gives an explicit predetermined upper exponent to compare against the new obstruction.

\end{proof}

\paragraph{The predetermined half of Theorem 1}
For $S\le N$, Theorem 2 and $1+2S\le2(1+S)$ imply the claimed lower bound on $P_N$, since $1-\alpha\ge0$. Unit steps give its upper bound. The infimum is over a nonempty set, since this schedule is feasible.

If some $\beta<\alpha$ were feasible in the exponent definition in Section~\ref{sec2}, the lower bound would imply
\[
 (1+N)^{\alpha-\beta}\le2\cdot4^\alpha C
\]
for all $N$. This contradicts divergence of the left side. Unit steps make $\beta=\delta^2$ feasible with $C=2^{1-\delta^2}$. The scalar bounds in Section~\ref{sec3} now give the stated interval for $\mathcal L$.

\paragraph{Why a suffix matters for feedback}
The test in Section~\ref{sec2} uses the minimum in the pilot as a reference. Taking $j$ at this minimum makes the right side of the suffix inequality observable up to a factor depending on $\delta$. If every later report is too large, the sum on the left violates this bound. This is the argument behind the next theorem.

\section{Feedback from observed gradients}\label{sec5}
\begin{theorem}[The pilot test]
Choose $0<m<N$, put $a=(1-\delta)/(1+\delta)$, $b=a(1-\delta)^2$ and define
\[
 q=\min_{0\le i<m}Q_i,\qquad
 T=\frac{(N+1)/b-m}{N-m},\qquad A=Tq .
\]
Use unit steps through the pilot and until the first $i\ge m$ satisfying $Q_i\le A$. Such a hit occurs before $N$. Holding the point fixed thereafter ensures
\[
 G_N/\gap\le T/(mb).
\]
Using $1/(20N)$ for every remaining update, starting at the hit, gives $2T/(mb)$ with all steps positive. Theorem 6 permits repeated returns to larger steps.

\end{theorem}
\begin{proof} If a hit never occurs all steps are one. Let $j<m$ attain $q$. For $p=1-\delta^2$ one has $aQ_i\le p G_i$ and $(1-\delta)^2 G_j\le q$. The suffix inequality in Section~\ref{sec4} implies
\[
 (N-j+1)q\ \ge\ (1-\delta)^2 B_j\
 >\ b[m-j+(N-m)T]q\ \ge\ (N-j+1)q.
\]
The strict inequality uses the failed tests including when $q=0$. Summing unit-step descent on the pilot gives $amq\le\gap$. Therefore $(1-\delta)^2G_i\le A$ at the hit proves the frozen bound. With $h=1/(20N)$, Lipschitz continuity implies $G_{r+1}\le(1+2h)^2G_r\le (1+10h)G_r$. Hence $(2N-r)G_r$ cannot increase during the tail. \end{proof}

\paragraph{How much does the new threshold save?}
At $m=\lfloor N/2\rfloor$ the reference multiplier $2K=8(1+\delta)^2/(1-\delta)^4$ satisfies $4T\le2K$ for every $N\ge2$. Indeed $bT\le3-b\le bK/2$. For $N=60$, $T$ falls from $3200/81$ to $407/81$ at quarter error and from $288$ to $23.4$ at half error. These compare certificates for the same pilot length. The main rule uses a ceiling pilot.

For $x=m/N$ and $c=(N+1)/(Nb)$ the cost $NT/m=(c-x)/[x(1-x)]$ is minimized over real fractions at $\sqrt c/(\sqrt c+\sqrt{c-1})$ by completing the square. This optimizes the stated certificate. The globally optimal adaptive constant is unknown.

\paragraph{Two choices of pilot length.} The continuous minimizer concerns the frozen bound. The ceiling pilot in the main rule simplifies the analysis of recovery after a hit. The feedback guarantee will also account for how many updates remain.

\subsection{The exact radius of a safe update}\label{sec6}
A permanent switch to tiny steps can discard useful progress. To keep moving, we need to know how large the next true gradient can be given the current observation. In this section write $d=\delta$.

\begin{theorem}[Exact multiplier on the observed norm]
For a unit-smooth convex function put $u=g(x)$, $y=u+e$,
$v=g(x-hy)$, $h>0$ and $0<d<1$. If $\|e\|\le d\|u\|$ then
\[
 \|v\|\le B_d(h)\|y\|,\qquad
 B_d(h)=\max\{1/(1-d),\ h-1/(1+d)\}.
\]
\end{theorem}
\begin{proof} Indeed completing the relative-error square gives
$\|u-y/(1-d^2)\|\le d\|y\|/(1-d^2)$.
Summing the smooth convex interpolation inequalities in the two
directions gives $\|v-u+(h/2)y\|\le(h/2)\|y\|$. The triangle inequality
therefore yields the multiplier
$d/(1-d^2)+|1/(1-d^2)-h/2|+h/2=B_d(h)$.
Both branches are attained for the same capped quadratic with
derivative $\min(x,1)$. The choices $x=1+h(1-d),e=-d$ and $x=1,e=d$
give the first and second branches, respectively, on their maximal
ranges. This proves the radius $2/(1-d^2)$ is exact for preserving
$(1-d)^2\|v\|^2\le\|y\|^2$. When $0<Q=\|y\|^2\le A$ the largest
step certified by the one-update inequality for the target
$(1-d)^2\|v\|^2\le A$ is
$1/(1+d)+\sqrt{A/Q}/(1-d)$.
The statement concerns a local test, so it makes no optimality claim for a
history-dependent policy. The Lean proof uses a decomposition into nonnegative squares.
\end{proof}

\paragraph{What this buys.} The trigger in Theorem 4 bounds the current true gradient. The exact multiplier bounds the gradient \emph{after} the next update. This lets us continue whenever the observation passes the test. We can then use a recovery step on the intervening updates. The inequality controls a gradient norm, so accepting a step does not imply a monotone objective.
\paragraph{Recovery on a failed test}
Let $w>0$ and take $h=2/(1+\delta^2w)$. Write $z=g_{i+1}-g_i$. Adding the two directions of (1) gives $(1+\delta^2w)\|z\|^2\le-2\langle g_i+e_i,z\rangle$. Thus
\[
 \delta^2w(G_{i+1}-G_i)\le\|e_i\|^2-\|e_i+\delta^2wz\|^2\le\delta^2 G_i.
\]
Consequently $wG_{i+1}\le(w+1)G_i$. Equality is attained if $\delta(2+\delta)w>1$. Set $a_0=\delta^2w$, $t=\sqrt{(2\delta w)^2-(1-a_0)^2}$. For $H_1(s)+x^2/2$ start at $(1+h,(1-a_0)/t)$ with error $(0,2a_0/t)$. Direct substitution gives equality.

\subsection{A rule that can resume full updates}\label{sec7}
\begin{theorem}[A positive-step feedback policy]
Given $N,m,\delta$, use the pilot and threshold $A=Tq$ from Section~\ref{sec5}. Fix $C>0$. For $i=0,\ldots,N-1$, query $y_i$ and apply the first relevant rule below.

\begin{enumerate}
\item During the pilot, or if no hit has yet occurred and $Q_i>A$, use $h_i=1$.
\item If $i\ge m$ and $Q_i\le A$, record a hit. Choose any positive $h_i$ satisfying
\[
 h_i\le \frac{1}{1+\delta}+\frac{\sqrt{A/Q_i}}{1-\delta}
\]
when $Q_i>0$. There is no upper restriction when $Q_i=0$.
\item If a previous hit occurred and $Q_i>A$, set $w=C+N-i-1$ and take $h_i=2/(1+\delta^2w)$. Test the next observation again.
\end{enumerate}
Return $x_N$. This general version can spend more than $N$ in total step length. It guarantees
\[
 \boxed{\displaystyle G_N/\gap\le\left(1+\frac{N-m-1}{C}\right)\frac{T}{mb}.}
\]

\end{theorem}
\begin{proof} A hit exists by Theorem 4. Take the last such $k$. Theorem 5 gives $(1-\delta)^2G_{k+1}\le A$, including when $Q_k=0$ since relative error then forces $g_k=0$. On the remaining steps use the recovery estimate from Section~\ref{sec6} with $w=C+N-i-1$. Telescoping gives
\[
 CG_N\le(C+N-k-1)G_{k+1}\le(C+N-m-1)A/(1-\delta)^2.
\]
Substitute $A=Tq$ and $amq\le\gap$. \end{proof}

\paragraph{Recovering the equal-budget rule}
Take $C=N+1/\delta^2$ and use $h_i=1$ on every hit. This is permitted by the radius in Theorem 5. The recovery step now equals the formula in Section~\ref{sec2}. Its bounds follow by $0\le 2N-i-1\le2N$, so the total length is at most $N$.

Since $C\ge N+1$, the multiplier in Theorem 6 is at most $(2N-m)/(N+1)$. Also $b(N-m)T=N+1-mb$. The guarantee is therefore at most
\[
 \frac{2N-m}{b^2m(N-m)}\le\frac6{Nb^2},\qquad m=\lceil N/2\rceil .
\]
Indeed $6m(N-m)-N(2N-m)$ vanishes for even $N$ and equals $m-2$ for odd $N\ge3$. The earlier positive-tail analysis gives $18/(Nb^2)$ with the floor pilot. These are bounds on the worst case.

\subsection{Completing the comparison}\label{sec8}
\begin{proof}[Proof of the adaptive half of Theorem~1]
For precision, a rule consists of maps $h_i(q)$ of an entire sequence of real numbers, invariant under changes to entries after $i$. Require nonnegative steps and total length at most $N$ on every sequence. A guarantee must hold on every trajectory satisfying the updates and the relative error condition. The policy in Section~\ref{sec2} belongs to this class. To implement the trigger without selecting a minimizing pilot index, compare the current $Q_i$ with $TQ_j$ for every $j<m$. Store the report history and update the point recursively. The trajectory thus defined satisfies the rule. The proof in Section~\ref{sec7} gives the upper bound on $A_N$.

For the lower bound, let $H_1$ be the capped quadratic from Section~\ref{sec3}. Start at $1+N$ and give exact reports. On the transcript $Q_i=1$ the rule fixes a sequence of steps with sum at most $N$. All its partial sums are at most $N$, so the trajectory stays in the region where the derivative is one. Causality ensures that the rule applied to the actual observations gives these same steps. The initial normalization is $1+2N$. This lower bound even applies pathwise to any method taking such steps with exact reports. \end{proof}

\paragraph{A finite separation test}
Put $K_\delta=6/b^2$. More generally fix $H\ge0$ and allow a predetermined competitor total length $HN$. If
\[
 \boxed{ N^\alpha>2K_\delta 4^\alpha(1+H)^{1-\alpha},}
\]
every such competitor has an instance with last-gradient score strictly above $K_\delta/N$. Indeed Theorem 2 gives a score at least
$1/[2\cdot4^\alpha(1+HN)^{1-\alpha}]$, and $1+HN\le N(1+H)$. Since $\alpha>0$, the test holds eventually for each fixed $H,\delta$. For $H=1$, the lower bound is uniform over all schedules, yielding strict separation of the infima. The sufficient horizon can be very large.

\paragraph{Interpretation.} The loss is measured against an inverse-linear terminal guarantee. A faster asymptotic order within this budget is excluded by the plateau. Prescribing a superlinear total length, returning the best visited point, or imposing centered errors changes the question. The effect of unrestricted step length is open here. The appendices treat the other two criteria.

\section{Why steps cannot stay in a fixed interval}\label{sec9}
\begin{theorem}[A common sequence of observations]
Fix $0<l\le U$, $0<\delta\le 1$, and any integer $B\ge2$. Put
\[
 M=\max(1,U),\quad \rho=\frac{\delta(B-1)l}{(B-1)l+M},\quad
 s=\lfloor \log_B(N+1)\rfloor .
\]
One instance and a single sequence of reported gradients, both fixed before the algorithm acts, force
\[
 \frac{G_N}{\mathcal D}\ \ge\ \frac{(1-\rho^2)^{-s}}{1+2UN}
\]
on every trajectory with steps in $[l,U]$, including adaptive and randomized choices pathwise.
\end{theorem}

\begin{proof} Use the unit plateau starting at $1+UN$, so its derivative stays one. Partition the final $B^s-1$ updates into blocks of lengths $(B-1)B^j$, $j=s-1,\ldots,0$. Before each block the active coordinates have constant gradient norm $P$. Write $r=B^j$, $Z=P/\sqrt{1-\rho^2}$, $c=\rho Z$, $u=(\delta-\rho)Z$. A fresh coordinate starts at zero with cap $c$ and reports zero before the block, $-u$ during it and $c$ thereafter. During the block its true derivative $t$ lies in $[0,c]$. Since $(u+t)^2-\delta^2t^2$ increases there, the squared error is at most $\delta^2(P^2+t^2)$ by equality at $c$. At the block end its position is at least $u(B-1)lr=cMr\ge c[1+U(r-1)]$. Hence its derivative stays $c$ throughout the remaining $r-1$ updates. The new norm is exactly $Z$. All caps and reports are independent of the realized steps. Multiply over blocks.
\end{proof}

\textbf{Consequence.} For a uniform $C/N$ guarantee, choose any positive integer $m$ such that $(1-\delta^2/4)^{-m}>C(1+2U)$. Set $B=1+\lceil M/l\rceil$, giving $\rho\ge\delta/2$. If $N+1\ge B^m$ the guarantee fails. Consequently
\[
 (N+1)l^m < (3M)^m .
\]
For fixed $U,\delta,C$ the step floor must therefore shrink at least polynomially. The requirement concerns the permitted range. Individual trajectories may use only larger steps. The best power remains open.

The impossibility also holds in expectation over a finite random seed with arbitrary probability weights. The same deterministic sequence of reported gradients is used for every seed. Errors are the differences from the true gradients at the visited points. They need not be centered.

\paragraph{The same obstruction with memory.}
For triangular methods $x_j=x_0-\sum_{i<j} w_{ji}y_i$ with any $l\le w_{ji}\le U$, the radix bound and power condition hold without change. To see this, fix a row $j$. The point $x_j$ is precisely the ordinary descent point at time $j$ using steps $w_{ji}$ for $i<j$ and $l$ thereafter. The preceding construction tests every such row against the \emph{same} reported vector sequence. This proves relative admissibility at each query and the score bound at the final row, even if coefficients depend on reports.
For heavy ball from rest with $h_i\in[l,U]$ and $0\le\beta_i\le\bar\beta<1$, replace $U$ by $U/(1-\bar\beta)$ throughout. Indeed each report has initial weight $h_i$ and later increments are successively multiplied by the momentum coefficients. The resulting weight lies between $h_i$ and $h_i/(1-\bar\beta)$.

\section{What the comparison does and does not show}\label{sec10}
\paragraph{The information available to the method}
Knowing the horizon and observing the current noisy gradient are two distinct resources. In Theorem 1 the horizon is shared. A predetermined scheme already uses the vector $y_i$ in its update. The feedback method also uses its norm to set the size of that update. Both classes must spend at most $N$ normalized units of step length. Under these conditions the feedback advantage is a change in the worst-case power of $N$ for the final squared gradient.

Vernimmen and Glineur~\cite{r1} analyze relatively inexact gradient descent with constant steps, including performance estimation for multiple iterations. Their minimum-gradient criterion is relevant to Appendix B. Their work on anytime minimization~\cite{r2} studies the final gradient when a single exact-gradient method must operate without knowing the horizon. The proof in Section~\ref{sec3} constructs a separate obstruction at each horizon, with errors allowed. The bounds here also use an initial objective gap. An initial distance constraint, as in Thirumal~\cite{r3} for exact fixed steps, poses a different extremal problem.

\paragraph{Why look at periodic schedules?}
If a method may be judged at its best post-update point, the last gradient can be discarded. Theorem 1 then leaves open a concrete question. Does allowing even a short repeating schedule strictly improve the best guarantee of a constant step, when the constant itself may depend on the horizon? Appendices A and B answer this for two error levels and two oracle models.

A block certificate can be repeated without knowing the number of repetitions. It pays for a weighted sum of squared gradients by the function decrease over a whole block. This allows a long step that need not decrease the objective on its own. The results do not imply that period six is optimal, that it beats every shorter periodic scheme, or that the displayed row is tight. Prior work gives numerical designs for inexact methods~\cite{r4}, stochastic interpolation methods~\cite{r5}, and composition rules for exact-gradient schedules~\cite{r6}.

\paragraph{Limits of the application}
The guarantees use a known curvature scale and error level. They quantify worst-case stationarity, without predictions about generalization or elapsed time. The question of whether centered noise also creates a final-iterate feedback gap remains open here.

\paragraph{Reading the appendices.} Appendix A takes the expectation before minimizing. Appendix B uses a pathwise minimum under adversarial errors. Appendix C changes the allowed total step length. The results in those appendices do not enter Theorem 1.

\appendix
\section{Centered errors}\label{sec11}
\begin{theorem}[Constant-step minimax limit and stability]
In Appendix A replace the pathwise error bound by the conditional moment bounds below. For each positive horizon $N$, let $M_N$ denote the infimum of all uniform guarantees on $\min_{1\le j\le N}\mathbb E G_j/\mathcal D$ attainable by a nonnegative constant step $h$ chosen for that horizon. The start is fixed. The space is finite with arbitrary probability weights. Given each positive-mass past error history, $e_j$ has mean zero and second moment at most $\delta^2 G_j$. For $0<\delta\le 1/\sqrt 3$, define $s=\sqrt{1+\delta^2}$, $c_*=2(s-\delta)^2$, $h_*=2-2\delta/s$. Then
\[
 (1+2Nc_*)^{-1}\le M_N\le 1,\qquad NM_N\longrightarrow(2c_*)^{-1}.
\]
The upper bound one follows by taking $h=0$. The limit is attained asymptotically by $h_*$, and every asymptotically optimal sequence of certified steps converges to $h_*$. In fact any $h$ guaranteeing $(1+2Nc_*-\varepsilon)^{-1}$ with $\varepsilon<2Nc_*$ must satisfy
\[
 N(1+\delta^2)(h-h_*)^2\le\varepsilon.
\]
\end{theorem}
\begin{proof} Indeed a guarantee below one excludes $h=0$ and $h(1+\delta^2)\ge2$ by the pure quadratic witness. For $c(h)=h-h^2\delta^2/(2-h)$ the remaining branch gives $2N(c_*-c(h))\le\varepsilon$ while $(2-h)(c_*-c(h))=s^2(h-h_*)^2$. For any guarantees $r_N$ with $Nr_N\to1/(2c_*)$, substitute $\varepsilon=1+2Nc_*-1/r_N=o(N)$.

\par\smallskip\noindent\emph{Lower construction.} Use a unit Huber plateau and a quadratic plane, $f(x,z)=H_1(x)+\|z\|^2/2$. For $0<h<2/(1+\delta^2)$ start at $x_0=1+Nh$ and $\|z_0\|^2=r=h\delta^2/[2-h(1+\delta^2)]$. In the plane take a fresh fair sign times a perpendicular vector of length $\delta\sqrt{1+r}$. Then $(1-h)^2r+h^2\delta^2(1+r)=r$ pathwise. The score is $1/(1+2Nc(h))$. Flipping the current sign preserves the past and the mass, and negates the error. The branch exclusions above follow by using the quadratic alone with perpendicular sign noise.

\par\smallskip\noindent\emph{Matching upper bound.} Set $h=h_*$, $B=h/(2-h)$, $D=h(2-h(1+\delta^2))$, $U_i=\mathbb E G_i$ and $\Delta_i=2\mathbb E(f_i-f_{i+1})$. Then
\[
 \Delta_i\ge DU_i,\qquad
 \Delta_i\ge(2c_*-B)U_i+B U_{i+1}.
\]
Smoothness gives the first. For the second combine forward interpolation with $(h-1)/(2-h)$ times the sum of both directions. Center the cross term at $z_i=\nabla f(x_i-hg_i)$, known before the query. This gives $\mathbb E\ip{e_i}{g_{i+1}}\ge-h\mathbb E\|e_i\|^2$.

Choose an integer $m>B/D$. Give the second bound weight $(i+1)/m$ for $i<m$, and one thereafter. Each startup coefficient is at least $\min(D,2c_*)-B/m>0$, since $D=(2-h)c_*\le2c_*$. For $N\ge m$ the remaining mass including the terminal unit is $1+2c_*(N-m)+B$. This proves the upper limit. \end{proof}

\subsection{A comparison from the first complete block}\label{sec12}
\begin{theorem}[Centered periodic schedules]
Let $N$ be a positive multiple of the chosen length. Repeat that row for $N$ steps. Then
\[
 \min_{1\le i\le N}\frac{\mathbb E G_i}{\gap}
 \le U_N(s):=\frac{1}{1+2Ns}< (1-\gamma)M_N .
\]
Here $\gamma$ is the threshold in the last column expressed as a fraction, for example $.045$ in the first row. The index is common to all outcomes. This claim supplies no online procedure for finding that index.
\end{theorem}

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{4pt}\begin{tabular}{cclrr}\toprule
$\delta$&Length&Repeated normalized steps&$s$&Gain\\\midrule
$.25$&2&$1.715,1.346$&1.289&$>4.5\%$\\
&3&$1.905,1.548,1.317$&1.340&$>8.0\%$\\
&4&$1.412,2.528,1.531,1.267$&1.376&$>10.4\%$\\
&6&$2.157,1.361,2.414,1.605,1.511,1.143$&1.440&$>14.4\%$\\\midrule
$.50$&2&$1.444,.970$&.809&$>4.2\%$\\
&3&$1.597,1.205,.892$&.847&$>8.1\%$\\
&4&$1.695,1.355,1.161,.831$&.873&$>10.9\%$\\
&6&$1.826,1.483,1.420,1.273,1.018,.742$&.913&$>14.9\%$\\\bottomrule
\end{tabular}\end{center}
For period six, the gain is also strictly above $15\%$ from $N=18$ at quarter error and above $16\%$ from $N=30$ at half error, retaining $6\mid N$.

\begin{proof} The block certificates in Section~\ref{sec13} give $U_N(s)$. By Theorem 8 it suffices that $1+2Nc_*<(1-\gamma)(1+2Ns)$. Substitute the strict upper bounds $c_*<1.2193$ and $c_*<.764$, respectively. The resulting affine inequalities hold at the first specified horizon and have positive slack increasing with $N$. \end{proof}

\paragraph{Two probability models}
Theorems 8 and 9 also hold with $M_N$ defined separately for the following class. Use a normalized positive linear expectation on any outcome set. Its linear domain must contain the objectives, squared gradient and error norms, adjacent gradient pairings and all pairings of a gradient, trial gradient or error with any error. Write $z_j=\nabla f(x_j-h_jg_j)$ in unit coordinates. For $i<N$ require
\[
 \mathbb E\|e_i\|^2\le\delta^2\mathbb E G_i,\quad
 \mathbb E\langle e_i,g_j\rangle=\mathbb E\langle e_i,z_j\rangle=0\ (j\le i),\quad
 \mathbb E\langle e_i,e_j\rangle=0\ (j<i).
\]
These are explicit assumptions. For finite laws the actual conditional mean and variance conditions imply them by grouping paths with the same history. The finite sign trees therefore supply lower examples for both classes. No measure-theoretic conditional-expectation result on general spaces is invoked.

\subsection{Why a block can pay for a long step}\label{sec13}
\paragraph{The common certificate}
Consider one block with $r$ steps and a fixed curvature scale of one. An update expresses every displacement as a linear combination of gradients and errors. At actual or trial points write
\[
 A_{ij}=2\langle x_i-x_j,g_j\rangle+\|g_i-g_j\|^2 .
\]
By (1), $A_{ij}\le 2(f_i-f_j)$. Use nonnegative coefficients $\lambda_{ij}$ whose net outward flow is one at the start, minus one at the endpoint and zero elsewhere. Choose $p_i,w_i\ge0$ with $\sum_{i=1}^{r}w_i=2rs$. The deterministic certificates write
\[
 \sum_{ij}\lambda_{ij}A_{ij}
 +\sum_{i=0}^{r-1}p_i(\|e_i\|^2-\delta^2G_i)
 -\sum_{i=1}^{r}w_iG_i
\]
as a nonnegative sum of squared norms. Thus $2(f_0-f_r)\ge\sum w_iG_i$. For the centered model, include noiseless trial points $x_i-h_i g_i$ and additional signed multiples of $\langle e_i,v\rangle$ for vectors $v$ covered by the moment tests. These extra terms vanish in expectation. Take expectations before discarding the variance terms. In both cases, sum across blocks and add the terminal unit $G_N\le2(f_N-f_*)$ in the appropriate model. The total weight is $1+2Ns$, proving the bound for the corresponding minimum.

\paragraph{What the computation certifies}
The search for numerical schedules is separate from the proof. For example, the six-step adversarial block at $\delta=.25$ certifies
\[
 3.04721G_5+9.69679G_6\le2(f_0-f_6).
\]
Only the last two gradients carry positive weight in this block. A longer intermediate update can be included because the function drop is assessed across all six updates. The certificate cannot by itself prove that this step is necessary.

The Lean formalization gives rational multipliers, proves the square identities and derives bounds for repeated schedules with the listed decimal steps interpreted as exact rationals. In the stochastic case a finite conditional proof and a proof using linear expectations are both included. The custom functions \file{BlockBridge.Valid} and \file{NoiseBridge.FiniteScore} express the two different minima explicitly.

\section{Periodic steps for the best visited point}\label{sec14}
Return to the pathwise error constraint from Section~\ref{sec1}. Let $D_N$ be the infimum of uniform guarantees on $\min_{1\le i\le N} G_i/\gap$ over all nonnegative constant steps chosen for horizon $N$. There is no length cap in this comparison. At each of the two error levels, write $c_{\rm adv}$ for the sharp coefficient defined by $\lim N D_N=1/(2c_{\rm adv})$.

\begin{theorem}[Strict improvements against constant steps]
For each row below and every positive multiple $N$ of its length, repeating the indicated steps gives
\[
 \min_{1\le i\le N}G_i/\gap\le U_N(s)<D_N.
\]
The last column gives the limit of $100[1-U_N(s)/D_N]$ in percent, rounded to two decimal places. It compares a certified periodic bound with the exact constant-step benchmark.
\end{theorem}
\begin{center}\small\renewcommand{\arraystretch}{1.24}
\setlength{\tabcolsep}{4pt}\begin{tabular}{cclrr}\toprule
$\delta$ & Length & Normalized steps in order & $s$ & Reduction\\\midrule
$.25$ & 2 & $1.478,1.191$ & $.967$ & $2.84\%$\\
 &3&$1.642,1.323,1.152$&$.994$&$5.48\%$\\
 &4&$1.26,1.99,1.31,1.13$&$1.015$&$7.43\%$\\
 &6&$1.258,2.510,1.218,1.630,1.282,1.080$&$1.062$&$11.53\%$\\\midrule
$.50$ &2&$1.207,1.031$&$.547$&$.78\%$\\
 &3&$1.294,1.093,1.008$&$.552$&$1.68\%$\\
 &4&$1.363,1.156,1.034,1.001$&$.555$&$2.21\%$\\
 &6&$1.110,1.559,1.180,1.063,1.006,1$&$.558$&$2.74\%$\\\bottomrule
\end{tabular}\end{center}
\begin{proof} The preceding certificates give the first inequality. For every $N\ge1$ the constructions in Section~\ref{sec15} imply $D_N\ge1/(1+2NC)$ with $C=.940$ or $.54273$, respectively. Every row has $s>C$. For period six the stronger finite inequalities are
\[
 U_N(1.062)<.8935\,D_N\quad(\delta=.25),\qquad
 U_N(.558)<.9762\,D_N\quad(\delta=.50).
\]
They follow by cross multiplication for $N=6t,\ t\ge1$. The sharp asymptotic limit in Section~\ref{sec15} gives $100(1-c_{\rm adv}/s)$ for the last column. Rational enclosures in the proof archive certify every rounding. \end{proof}

\paragraph{Interpretation.} The finite gains for period six exceed $10.65\%$ and $2.38\%$ starting at six updates. The larger rounded asymptotic gains are not guaranteed at that first horizon. The comparisons do not identify the best schedule of a given period.

\subsection{Deriving the adversarial benchmark}\label{sec15}
Write $d=\delta$, and let
\[
 c_d(t)=\frac{(1-t^2)^2-d^2(1+t^2)^2}{2(1-t)^2}.
\]
For $d=.25$ choose a root $t_*$ of $15-34t+30t^3-15t^4$ in $[.54517,.54518]$. For $d=.50$ use $3-10t+6t^3-3t^4$ in $[.31593,.31594]$. Existence follows from opposite endpoint signs. Set $c=c_d(t_*)$. The respective enclosures are
\[
 .9395768<c<.9395770,\qquad .5427294<c<.54272949.
\]
\paragraph{Obstruction for every constant $h$}
Use $H_1(x)+y^2/2$. If $h(1-d)\le c$, start at $(1+Nh(1-d),0)$ and underestimate the gradient by fraction $d$. The first coordinate stays on its plateau. If $h(1+d)\ge2$, start at $(0,1)$ and overestimate by fraction $d$. The second gradient component has nondecreasing magnitude. Each case gives score at least $1/(1+2Nc)$.

Otherwise $t=\sqrt{h-1}$ satisfies $2t>c$ and $t^2\le(1-d)/(1+d)$. Put $w=\sqrt{2t/c-1}$ and prescribe $x_i=1+2t(N-i)$, $y_i=(-1)^i w$ as the two coordinates. The update determines the errors. To check admissibility let $P(t)=2c(1-t)^2-(1-t^2)^2+d^2(1+t^2)^2$. The error slack times $h^2$ equals
\[
 h^2d^2(1+w^2)-(2t-h)^2-(2-h)^2w^2=(2t/c)P(t).
\]
The root equation gives a factor $(t-t_*)^2$ in $P(t)$. The remaining factor is
$2c+2+2d^2-(1-d^2)(t^2+2tt_*+3t_*^2)$, positive in the specified range. The constant squared gradient $1+w^2$ gives score $1/(1+2Nc)$.

\paragraph{Matching leading term}
Take $h=1+t_*^2$. Equation (1) and the relative error bound give $2(f_i-f_{i+1})\ge u G_i+v G_{i+1}$ with
\[
 u=\frac{1-ht_*-t_*^2-h^2d^2t_*/(t_*-h+1)}{1-t_*},
 \qquad v=\frac{2t_*}{1-t_*},\qquad u+v=2c .
\]
The square identity in \file{Sharp.identity} certifies this step. At quarter error, use $.54G_1$ for the first drop since $u$ can be negative and $.54+u\ge0$. At half error the first drop is nonnegative and $u,v\ge0$. Summing from the second step and adding the terminal unit gives a denominator at least $1+2(N-1)c$. This proves $ND_N\to1/(2c)$.

\section{Varying the step budget}\label{sec16}
\begin{theorem}[A constrained minimax identity]
Assume exact gradients. For $N\ge42$ and $0\le B\le 2N$ the least uniform guarantee for $\min_{1\le j\le N}G_j/\gap$ under $\sum_{i<N}h_i\le B$ is
\[
 \boxed{\frac1{1+2B}} .
\]
One predetermined schedule attains it. Even an instance-dependent choice of the entire trajectory cannot improve this value. At $B=2N$ the formula gives $1/(1+4N)$.
\end{theorem}

\begin{proof} Use the unit plateau starting at $1+B$ for the lower bound. When $B=0$, stay at the start and use the terminal bound. For $B=2N$, the following exact blocks of length $r$ have total length $2r$ and certify $4rG_r\le 2(f_0-f_r)$, with indices local to the block.
\[
\begin{array}{c|l}
7&(1.49,2.38,1.40,3.98,1.40,1.95,1.40)\\
8&(1.49,2.38,1.40,4.35,1.45,1.88,1.40,1.65)
\end{array}
\]
With $v=N\bmod7$ and $u=\lfloor N/7\rfloor-v$ we have $u,v\ge0$ and $7u+8v=N$. For any $0<B\le2N$ apply their concatenation to $\lambda f$, where $\lambda=B/(2N)$. This function satisfies the unit model. Equivalently multiply all steps on $f$ by $\lambda$. The squared gradients scale by $\lambda^2$ and function differences by $\lambda$, giving $2B\min_j G_j\le2(f_0-f_N)$. Add one terminal unit. \end{proof}
\paragraph{What changes when more length is permitted}
For $\delta=.01$, use the seven steps
\[
 (1.49,2.38,1.40,4.48,1.40,1.96,1.40).
\]
For $m\ge1$ blocks the endpoint weights are $28.56$ each plus one unit on the last. Thus
\[
 \min_{1\le j\le m}G_{7j}/\gap\le1/(1+28.56m)<1/(1+28m).
\] 

For $\delta=.005$ the same schedule certifies weight $28.84$ per endpoint. Choose an endpoint $7s$ minimizing its \emph{observed} squared direction norm. Count one extra call at the last endpoint, so the call budget is $N=7m+1$. The relative error bound gives $199^2G_{7s}\le201^2G_{7j}$ for all $j$. Consequently,
\[
 \frac{G_{7s}}{\gap}\le\frac{(201/199)^2}{1+28.84m}
 < \frac1{1+4N}\qquad(m\ge15).
\]
The strict comparison includes the final query.

\paragraph{Where the gain comes from.} The new block spends $14.51$ per seven updates. In the deterministic selection comparison $14.51m>2(7m+1)$. The advantage comes from relaxing the step budget. It says nothing about the best unrestricted exact-gradient method.

\clearpage
\paragraph{Lean statements.}
The following declarations give entry points to the formal proofs. Some statements combine several results. The two minima in Appendices A and B differ in the order of minimization and expectation.

\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Theorem & Result & Lean declaration\\
\midrule
1 & Terminal comparison & \file{LastComparison.both}\\
2 & Predetermined lower bound & \file{PulseGain.score}\\
3 & Unit steps & \file{Freeze.openLoop}\\
4 & Pilot threshold & \file{Freeze.triggerNew}\\
5 & One-step multiplier & \file{Freeze.sharpStep}\\
6 & Feedback policy & \file{Feedback.adaptiveAfter}\\
7 & Bounded step range & \file{Oblivious.necessary}\\
8 & Centered errors & \file{NoiseBridge.conditional_sharp}\\
9 & Periodic gains & \file{NoiseBridge.quarter15}, \file{NoiseBridge.half16}\\
10 & Adversarial errors & \file{BlockBridge.literal}\\
11 & Exact gradients & \file{TravelBudget.exactBudget}\\
\bottomrule
\end{tabular}
\end{center}

All mathematical bounds use a finite-dimensional real space with arbitrary finite coordinate type. The model equivalence and the deterministic normalization are proved. The stochastic results are stated in normalized coordinates. The finite version uses conditional expectations on the atoms of the observed error history. The second version assumes the moment tests in Section~\ref{sec12}.

The equations in the proof text sometimes collect several inequalities into one display. The Lean proofs can use different factorizations, auxiliary constants, or intermediate formulations. All tables in the mathematical appendices are backed by rational bounds or exact rounding intervals. The periodic certificates and the proofs of their repetition are part of the formal development.

\paragraph{Acknowledgment.}
OpenAI Codex assisted with developing the arguments, writing and checking the Lean formalization, and drafting the manuscript.

\end{document}